\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,hyperref,url}
\calclayout
\hypersetup{colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black,
 pdftitle={Permanent monotonicity in order four via flags of the Birkhoff polytope},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\newcommand{\per}{\operatorname{per}}

\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\mathrm d}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\title[Permanent monotonicity in order four]{Permanent monotonicity in order four via flags of the Birkhoff polytope}
\author{Jon McBee}
\address{Independent Researcher, Coracle}
\email{jon@coracle.us}
\thanks{ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint, v1.0. CC BY 4.0.
\href{https://doi.org/10.5281/zenodo.25108864}{doi:10.5281/zenodo.25108864}.}
\date{December 11, 2026}
\subjclass[2020]{15A15, 15B51, 52B12, 05C70}
\keywords{Permanent, doubly stochastic matrix, Birkhoff polytope, Holens--\DJ okovi\'c inequality, exact computation}
\begin{document}
\begin{abstract}
On the segment from the uniform doubly stochastic matrix of order
four to any other doubly stochastic matrix, the permanent increases
strictly. The derivative at the outer endpoint vanishes in exactly
72 nonconstant directions, those ending at the midpoint of two
permutation matrices differing by a four-cycle. We prove the
corresponding sharp inequality between the permanent and the
sum of the permanents of its third-order submatrices. A
computer-assisted proof covers the cone of nonnegative matrices
with equal line sums by flags of supports. Of 32,688 flag
representatives, 25,944 have nonnegative quartic coefficients
immediately. At most five binary subdivisions suffice for each of
the others. Two integer calculations verify the cover and all equality
cases. A separate argument gives a quantitative derivative bound.
\end{abstract}
\maketitle

\section{An endpoint inequality}

Write $\Omega_n$ for the set of real nonnegative $n\times n$ matrices
with every row and column sum one. Put $J_n=\one\one^T/n$ and
\[
  f_A(t)=\per\big((1-t)J_n+tA\big),\qquad 0\le t\le1 .
\]
Let $\sigma_k(A)$ be the sum of the permanents of the
$\binom nk^2$ submatrices of order $k$, including $\sigma_0=1$.
Thus $\sigma_n=\per$. Following Friedland and Minc~\cite{FM},
Problem 8 in the list reproduced by Cheon and Wanless~\cite[pp.~335--336]{CW}
asks for the boundary points $A$ for which $f_A$ increases. We show
that in order four every boundary point qualifies. The endpoint
derivative distinguishes 72 of them.

\begin{theorem}\label{th:main}
For every $A\in\Omega_4$,
\begin{equation}\label{eq:end}
       D(A):=16\per A-\sigma_3(A)\ \ge\ 0.
\end{equation}
Equality holds precisely at $J_4$ and at
\begin{equation}\label{eq:mid}
       M=\tfrac12(P+Q),\qquad P,Q\text{ permutation matrices},
       \qquad P^{-1}Q\text{ a four-cycle}.
\end{equation}
There are 72 distinct matrices in \eqref{eq:mid}.
\end{theorem}

\begin{theorem}\label{th:deriv}
Let $A\in\Omega_4$ and $S=\|A-J_4\|_F^2$. For $0\le t\le1$,
\begin{equation}\label{eq:quant}
 f'_A(t)\ \ge\ \frac{t^3}4 D(A)+\frac{t(1-t)(3+t)}{24}\,S .
\end{equation}
Equality in this estimate at an interior $t$ holds exactly for $J_4$
and the matrices $(4J_4-P)/3$ with $P$ a permutation matrix.
If $A\ne J_4$, then $f'_A>0$ on $(0,1)$ and $f_A$ is strictly
increasing on $[0,1]$. At $t=1$, $f'_A(1)=D(A)/4$.
\end{theorem}

For a midpoint \eqref{eq:mid}, direct expansion gives
\[
 f_M(t)=\frac3{32}+\frac{t^2}{16}-\frac{t^4}{32},\qquad
 f'_M(t)=\frac{t(1-t^2)}8 .
\]
Thus strict increase allows a stationary boundary point.
Monotonicity for these particular midpoints already follows from
the full-cycle results of Sinkhorn and London~\cite{Sinkhorn,London}.
Lih and Wang~\cite{LW} treated order three. Foregger~\cite{Foregger}
gave several order-four cases. Lavi's account~\cite{Lavi} also records
the equality classification under a bound of two on each row and
column support. Our assertion concerns arbitrary supports in order four,
including the exclusion of all further equality cases.
Wanless~\cite{Wanless} gives failures of the general
Holens--\DJ okovi\'c conjecture, including at the top order.
No higher-order extrapolation is used here.

\section{From the endpoint to the segment}\label{sec:path}

Write $X_t=(1-t)J_n+tA$. In differentiating $\sigma_k(X_t)$
at $t=1$, choosing a differentiated entry from $A$ counts every
matching
$k$ times. Choosing it from $J_n$ extends each $(k-1)$-matching in
$(n-k+1)^2$ ways with weight $1/n$. Hence
\begin{equation}\label{eq:identity}
 \left.\frac{\dd}{\dd t}\sigma_k(X_t)\right|_{t=1}
 =k\sigma_k(A)-\frac{(n-k+1)^2}{n}\sigma_{k-1}(A).
\end{equation}
Since $f_{X_t}(u)=f_A(tu)$, we have $t f'_A(t)=f'_{X_t}(1)$.
Consequently, at a fixed order $n$, monotonicity for every $A$
is equivalent to the weak top inequality
$\sigma_{n-1}(A)\le n^2\per A$ throughout $\Omega_n$.
The same argument applies to each $\sigma_k$. In order four,
Theorem~\ref{th:main} alone gives strict increase away from $J_4$,
since $X_t$ is positive and nonuniform for $0<t<1$ and $A\ne J_4$.

\begin{proof}[Proof of Theorem~\ref{th:deriv} assuming Theorem~\ref{th:main}]
Set $B=A-J_4$ and $T=\sum_{i,j}B_{ij}^3$. All line sums of $B$
vanish. Thus
\[
 \sigma_2(B)=S/2,\qquad \sigma_3(B)=2T/3 .
\]
Indeed, $k!\sigma_k$ sums over ordered tuples of entries with
distinct rows and distinct columns. Enforce distinctness by
inclusion--exclusion separately in the two sets of labels. Any
singleton block in either partition gives a zero line sum. For
two labels the coefficient of identifying both is $-1$, and for
three labels the coefficient of identifying all is $3-1=2$.
Squaring these coefficients gives the two formulas.
Expanding by the entries selected from $tB$ yields
\[
 f_A(t)=\sum_{k=0}^4 \frac{(4-k)!}{4^{4-k}}\sigma_k(B)t^k
       =\frac3{32}+\frac{S}{16}t^2+\frac{T}{6}t^3+(\per B)t^4 .
\]
The quartic term cancels in
\begin{equation}\label{eq:cancel}
 f'_A(t)-t^3 f'_A(1)
  = t(1-t)\left(\frac{1+t}{8}S+\frac{t}{2}T\right).
\end{equation}
For a row $x$ of $B$, choose a minimum entry $-a$ and call the
other three entries $y_1,y_2,y_3$. Then $0\le a\le1/4$ and
$\sum_j y_j=a$. Expanding the squares and using this sum gives
\[
 \sum_i x_i^3+\frac{2a}{3}\sum_i x_i^2
  =\sum_{j=1}^3 (y_j-a/3)^2(y_j+4a/3)\ \ge\ 0.
\]
It follows that $T\ge-S/6$. Equality requires every row of $A$ to
be uniform or a permutation of $(0,1/3,1/3,1/3)$. If $h$ rows
are uniform, each column must contain $(4-h)/4$ zeros. Integrality
forces $h=0$ or $4$. This proves both the estimate and its equality
statement by \eqref{eq:identity} and \eqref{eq:cancel}.
Theorem~\ref{th:main} now gives the strict assertions.
\end{proof}

\begin{corollary}
For $A\in\Omega_4\setminus\{J_4\}$ all three functions
$\sigma_k(X_t)$, $k=2,3,4$, increase strictly on $[0,1]$.
Only $k=4$ can have zero derivative at $t=1$.
\end{corollary}
\begin{proof}
The same matching expansion gives
$\sigma_2(A)=9/2+S/2$ and
$\sigma_3(A)=3/2+S/2+2T/3$. Hence
$\sigma_3(A)-\sigma_2(A)/3\ge 2S/9$.
Use \eqref{eq:identity} and apply these estimates also to $X_t$.
\end{proof}

\section{Cones indexed by flags}\label{sec:flags}

Let $\mathcal C$ be the cone of nonnegative $4\times4$ matrices
with a common line sum $w=w(X)$. Homogenize \eqref{eq:end} by putting
\[
 H(X)=16\per X-w(X)\sigma_3(X).
\]
The function $w$ is linear on the space of matrices with equal line sums.
For $X\ne0$ in $\mathcal C$, $H(X)=w^4D(X/w)$.
We next give a finite cover on which coefficients certify the sign.

A support $F$ is a subset of the 16 positions. Write $\mathcal P(F)$
for the permutation matrices supported in $F$ and set
\[
     V_F=\sum_{P\in\mathcal P(F)}P,\qquad w_F=|\mathcal P(F)|.
\]
Call $F$ admissible if it is nonempty and the support of $V_F$ is
exactly $F$. The normalized matrix $V_F/w_F$ is the average of
the vertices of the face specified by vanishing outside $F$.
Every nonzero $X\in\mathcal C$ has admissible support. Indeed, a
set of $k$ rows sends mass $kw$ to its neighbors, so there are at
least $k$ neighbors. Hall's theorem gives a supported permutation.
Subtract its smallest occupied entry times that permutation and
repeat on the smaller support. This decomposes $X$ into a nonnegative
sum of permutation matrices and proves admissibility.

\begin{lemma}\label{lem:cover}
The cones generated by $V_{F_0},\ldots,V_{F_r}$ over maximal chains
$F_0\subsetneq\cdots\subsetneq F_r$ of admissible supports cover
$\mathcal C$.
\end{lemma}
\begin{proof}
For $X\ne0$ with support $F$, let
$t=\min_{ij\in F}X_{ij}/(V_F)_{ij}>0$.
Then $X-tV_F$ belongs to $\mathcal C$ and has strictly smaller
support. Iterate until the residual vanishes. The resulting chain
extends to a maximal chain by inserting supports with coefficient
zero. The zero matrix belongs to every cone.
\end{proof}

\subsection*{Exhaustive generation}
Number rows and columns from 0 in the calculation. Encode a support
by $\sum_{ij\in F}2^{4i+j}$. Test each nonempty mask against all
24 permutations, retaining it precisely when the union of the
contained permutations gives the mask. To find the immediate
successors of a retained mask, inspect its strict admissible
supersets in increasing integer order and keep a candidate if it
contains no previously kept one. This selects exactly the minimal
strict supersets, since strict inclusion increases the integer.
A maximal chain starts at a permutation and ends at the full mask.
All chains have ten members, as is also checked in the enumeration.

The independent row and column permutations preserve $H$, as does
transposition. We can therefore start at the identity mask $33825$.
Its stabilizer consists of simultaneous permutations of row and
column labels, optionally composed with transposition. At each
step retain the least next mask in each orbit of the current
stabilizer, then restrict the stabilizer to elements fixing the
chosen mask. Induction on prefixes gives one representative of each
orbit. Indeed, two extensions of the same prefix can be equivalent
only by a symmetry fixing that prefix.

There are 7,443 admissible supports. In increasing order of face
dimension the numbers are
\[
   24,\ 240,\ 978,\ 1968,\ 2176,\ 1392,\ 528,\ 120,\ 16,\ 1 .
\]
Counting suffixes recursively from the full mask gives 37,656,576
maximal flags, of which 1,569,024 start at the identity.
Each terminal stabilizer is trivial. The 32,688 representatives
therefore account for $48\cdot32{,}688=1{,}569{,}024$ flags.
An independent check ranks every identity flag by its successive
choices, using suffix counts as offsets, and marks its rank
once under the orbit expansion. It checks for collisions as well
as for omissions.

\section{A finite sign certificate}\label{sec:sign}

For ten rays $v_0,\ldots,v_9$ define the symmetric table
\begin{equation}\label{eq:table}
 C_{i_1i_2i_3i_4}=\sum_{E\subseteq\{1,2,3,4\}}(-1)^{4-|E|}
       H\left(\sum_{h\in E}v_{i_h}\right).
\end{equation}
This is $4!$ times the symmetric polarization of $H$. In the
expansion the alternating sum retains precisely the terms using all
four slots, even when some arguments coincide. It is enough to
store $\binom{13}4=715$ weakly increasing quadruples. With $m_j$
the multiplicity of $j$ in the quadruple, one obtains
\begin{equation}\label{eq:pol}
 H\left(\sum_j t_j v_j\right)
   =\sum_{i_1\le\cdots\le i_4}
        C_{i_1i_2i_3i_4}\prod_{j=0}^9\frac{t_j^{m_j}}{m_j!}.
\end{equation}

\begin{lemma}\label{lem:terminal}
Suppose all entries of $C$ are nonnegative. Let
$Z=\{i:C_{iiii}=0\}$. If $C_{iijj}>0$ for every distinct $i,j\in Z$,
then $H$ is nonnegative on the cone, and its nonzero zeros there
are exactly the rays with indices in $Z$.
\end{lemma}
\begin{proof}
Every summand in \eqref{eq:pol} is nonnegative for $t_j\ge0$.
The diagonal terms force every positive $t_j$ at equality to have
$j\in Z$. Two such positive coefficients would give a positive
mixed term. Conversely $C_{iiii}=24H(v_i)$.
\end{proof}

\subsection*{Subdivision rule}
If some entry is negative, take the lexicographically first quadruple
attaining the minimum. Let $a<b$ be its two smallest distinct
indices. Absence of a second index is a failure of the check.
In one child replace $v_a$ by $v_a+v_b$, and in the other replace
$v_b$ by this same sum. The first child contains the part with
$t_a\le t_b$ by writing the two terms as
$t_a(v_a+v_b)+(t_b-t_a)v_b$. The second contains the rest.
The two child cones thus cover their parent. Multilinearity updates
each entry by the binomial rule. For example, replacing $v_a$ where
$a$ occurs $m$ times gives
\[
 C'_{a^m I}=\sum_{h=0}^m\binom mh C_{a^{m-h}b^h I},
\]
where $I$ lists the remaining slots and indices are sorted for lookup.
This rule does not require division or approximation.

\begin{proposition}[Finite check]\label{prop:calc}
Starting at the flag representatives with $v_i=V_{F_i}$, every
branch passes Lemma~\ref{lem:terminal} after at most five subdivisions.
Every zero generator at a terminal cone is an unchanged original
generator. Among all original generators the zeros are precisely
the full support and the 72 supports with $w_F=2$ and $|F|=8$.
\end{proposition}
\begin{proof}[Computer-assisted proof]
The two standalone programs of Section~\ref{sec:verify} carry out
the finite enumeration in Section~\ref{sec:flags} and the recursion
above. To make the equality check explicit, start with the set of
indices marked by the stated support test and verify on all 7,443
supports that $H(V_F)$ is zero exactly when marked, and positive
otherwise. In each child remove the replaced index from the set.
At a terminal cone require that the marked set equal $Z$ and that
the mixed entries in Lemma~\ref{lem:terminal} be positive. An
unresolved negative entry at depth five is a failure.

\begin{center}
\begin{tabular}{rrrr}
\toprule
Depth & Cones visited & Subdivided & Certified \\
\midrule
0 & 32,688 & 6,744 & 25,944\\
1 & 13,488 & 3,264 & 10,224\\
2 & 6,528 & 1,512 & 5,016\\
3 & 3,024 & 624 & 2,400\\
4 & 1,248 & 168 & 1,080\\
5 & 336 & 0 & 336\\
\midrule
Total & 57,312 & 12,312 & 45,000\\
\bottomrule
\end{tabular}
\end{center}
Of the terminal cones, 36,192 have one marked index and 8,808
have two. For the latter the minimum entry of type $iijj$ on the
marked pair is 4,608 in the normalization \eqref{eq:table}.
There are no unresolved cones.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Lemmas~\ref{lem:cover} and \ref{lem:terminal} and
Proposition~\ref{prop:calc} give nonnegativity and reduce equality
to the stated original rays. The full support normalizes to $J_4$.
A support with two matchings and eight positions consists of two
disjoint permutations. Their relative permutation has no fixed
points. Two disjoint transpositions would give four matchings by
choosing independently on the two components. Thus the relative
permutation is a four-cycle. Conversely the union in \eqref{eq:mid}
is one alternating cycle, with just two perfect matchings. Its
normalized ray is $M$. There are $24\cdot6/2=72$ unordered pairs,
and the support determines the pair.
\end{proof}

\section{Verification and scope}\label{sec:verify}

The supplement contains the two standalone programs described below.
Neither requires input data. A third calculation checks the numerical
tables by a different identity. All sign and equality tests use integers.

\subsection*{Finite differences in C++20}
In \texttt{verify\_flags.cpp}, the function \texttt{defect} computes $H$
by expanding $\per(X+z\one\one^T)$ in the pair of columns used by the
first two rows. For each of the six choices let $p,q$ be the permanents
of the two complementary $2\times2$ blocks and $u,v$ their respective
entry sums. The contribution is $16pq-w(pv+qu)$, since the coefficient
of $z$ in the full permanent is $\sigma_3(X)$. The function
\texttt{polar} applies \eqref{eq:table} directly. The functions
\texttt{make\_faces}, \texttt{visit} and \texttt{certify} implement
the support enumeration, orbit recursion and subdivision test.

Signed 64-bit arithmetic suffices. Every initial ray has line sum at
most 24. Each matrix in \eqref{eq:table} has entries and line sum
at most 96, so the absolute sum of all terms of a single evaluation
is bounded by $(16\cdot24+16\cdot6)96^4$. The 16 evaluations together
give a bound below $2^{40}$. Each child update increases the bound
by at most $2^4$. The enforced depth limit of five therefore bounds
even the intermediate sums by $2^{60}$. The path counts are checked
during the recursion, and the mask and table indices are bounded
by $2^{16}-1$ and 714, respectively.

\subsection*{Direct labeled expansion in Python}
The independent \texttt{audit/verify\_flags.py} uses arbitrary-precision
integers. To see its formula, assign the first two labeled arguments
$X,Y$ to a two-row, two-column block $B$. Let $p_B(X,Y)$ be the sum
over both matchings and both assignments of the labels, and set
\[
 h_B(X,Y)=w(Y)\sum_{ij\in B}X_{ij}+w(X)\sum_{ij\in B}Y_{ij}.
\]
For the other two arguments use the complementary block $B^c$.
Suppressing the labels, the entry of $C$ is
\[
  \sum_B \left[p_B(8p_{B^c}-h_{B^c})+
                    (8p_B-h_B)p_{B^c}\right].
\]
Indeed, a labeled perfect matching fixes $B$ uniquely. In a term of
$w\sigma_3$, one label contributes its line sum and the missing row
and column determine its position in the completed matching. These are
exactly the terms subtracted above. The implementation sums over all
36 blocks. At a subdivision it independently expands each repeated
slot. For the cover relation it takes the minimal proper unions of a
support with one additional matching. Every immediate successor
must occur this way, since it contains a matching that uses a new
position. Equality supports are generated by testing the cycle type
of each pair of permutations.

\subsection*{A further check on all coefficients}
For sign vectors $s,t\in\{-1,1\}^4$ with first coordinates fixed to
$1$, write $L(X)=s^TXt$, $\epsilon=\prod_i s_it_i$ and
$h=L(\one\one^T)$. Average over the 64 pairs of signs. Then
\[
 C(X_1,X_2,X_3,X_4)=
 \mathbb E\left[\epsilon\left(
   16\prod_r L(X_r)-h\sum_r w(X_r)\prod_{u\ne r}L(X_u)
                      \right)\right].
\]
Indeed, averaging forces each of the last three row labels and each
of the last three column labels to occur an odd number of times.
With four slots, all four rows and columns must occur once each.
The term $h$ supplies the missing position in the second product.
The script \texttt{audit/sign\_crosscheck.py} reuses the Python
flag enumeration. It compares all 714,411 distinct initial entries
and evaluates child tables afresh on summed matrices, covering
852,303 distinct argument tuples in total.

\subsection*{What is formalized}
The Lean 4.33.1 supplement proves derivative identities, the cubic
estimate, the quantitative inequality with the endpoint term, and
abstract subdivision and equality lemmas. The joint conclusion on monotonicity
and endpoint equality in Lean assumes Theorem~\ref{th:main},
including its equality cases. We prove that theorem in
Sections~\ref{sec:flags}--\ref{sec:sign}, using the external
integer verification of Proposition~\ref{prop:calc}. The archive includes reproduction
instructions and a numbered proof with the dependencies of each claim.

\section*{Disclosure}
AI systems assisted extensively with the mathematics, literature
search, independent implementations, formalization and exposition.
This preprint has not undergone journal peer review.

\end{document}